\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=0.91in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\gap}{\gamma}
\title{The third distinct sum of complementary normalized Laplacian gaps}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every order \(n\ge6\), we determine the third distinct smallest
sum of the normalized Laplacian gaps of a simple graph and its
complement, with isolated vertices contributing zero rows. Exactly
one pair up to isomorphism and complementation attains the value.
It is represented by a cone over two cliques: unbalanced intact
cliques at odd orders, the balanced base with two incident edge
deletions in its larger clique at orders 6, 8, and 10, and the
balanced base with one deletion in its smaller clique at even
orders from 12 onward. We give exact root formulas and a proof
using established first-two-rank and connectivity results, a
stronger cone cutoff argument, strict Rayleigh comparisons, and
finite rational sign decisions. Independent exact checks through
order nine corroborate the proof. The classification concerns
the third distinct value, not subsequent ranks or research priority.
\end{abstract}

\section{Definition and exact theorem}
Let \(G\) be a finite simple undirected graph of order \(n\).
On its nonisolates the normalized Laplacian is
\(I-D^{-1/2}AD^{-1/2}\), with adjacency matrix \(A\) and degree
matrix \(D\); append zero rows and columns for isolates.
Let \(\gap(G)\) be its second smallest eigenvalue with multiplicity,
and set \(S(G)=\gap(G)+\gap(\overline G)\).
We identify complementary graphs and isomorphic graphs,
and rank \emph{distinct} values, counting ties once.
Write \(C(H)\) for a cone obtained by joining one new vertex
to all vertices of \(H\). A cone's complement is disconnected,
so its sum is its own gap.

Meng and Zhang~\cite[Theorems 1.1 and 1.3]{mz} established the
first two distinct values for \(n\ge6\). They are attained uniquely
as pairs by cones over the balanced two-clique base, and by
removing one edge in a largest clique of that base, respectively.
The third-rank question is a derived extension, not a stated
question of those authors. Their Proposition 3.4 concerns
the second cutoff; its exclusions cannot be extended without
new comparison arguments. In particular both imbalance two
and two missing edges arise here.

\begin{theorem}
For each \(n\ge6\), the third distinct smallest sum is \(\gap(C(H))\),
with \(H\) as specified below. Its only attaining graphs are
\(C(H)\) and its complement, up to isomorphism.
\begin{center}
\begin{tabular}{ll}
\toprule
Order & Base \(H\)\\
\midrule
\(n=2k+1,\ k\ge3\)&\(K_{k-1}\sqcup K_{k+1}\)\\
\(n=2k+2,\ k=2,3,4\)&\(K_k\sqcup(K_{k+1}-\text{two incident edges})\)\\
\(n=2k+2,\ k\ge5\)&\((K_k-e)\sqcup K_{k+1}\)\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
The symbol \(\sqcup\) denotes disjoint union, and \(e\) is a
single edge in the smaller clique. All candidates differ from
the first two by edge count or by component sizes and missing-edge
location after removing their unique apex. The two members
of each complementary pair are distinguishable by connectivity.
The extension of the eventual even-order rule to all even orders
fails exactly at 6, 8, and 10.

\subsection{Exact values}
In the odd case put \(a=k-1,\ b=k+1,\ m=a+b\).
The value is the least positive root of
\[
 mabx^2-(m^2+mab)x+m(m+1)-2ab=0.
\]
This is the intact two-clique quadratic from Meng and Zhang,
Proposition 3.1. At \(n=6\), the value is \(1/2\).
For \(n=8,10\) take the least positive roots, respectively, of
\[
 \begin{split}
 504x^4-2016x^3+2815x^2-1576x+280&=0,\\
 2160x^4-8208x^3+10813x^2-5576x+828&=0.
 \end{split}
\]
For even \(n\ge12\) use the least positive zero of the determinant
\[
 \begin{vmatrix}
 1-(k+1)x&0&0&-1\\
 0&(k-1)(1-x)&-(k-2)&-1\\
 0&-2&3-kx&-1\\
 -(k+1)&-2&-(k-2)&(2k+1)(1-x)
 \end{vmatrix}=0.
\]
On a connected graph the normalized gap is the least positive
zero of \(\det(L-xD)\) for \(L=D-A\). The four cells here
are the intact clique, the endpoints of the missing edge,
the rest of that clique, and the apex. The remaining within-cell
differences have eigenvalues \(1+1/(k+1),1,1+1/k\).
For \(k=3,4\) with two incident deletions use the intact clique,
the common endpoint, the other two endpoints, untouched vertices
and the apex. The matrix on these cells is
\[
 \begin{pmatrix}
 1-kx&0&0&0&-1\\
 0&(k-1)(1-x)&0&-(k-2)&-1\\
 0&0&k(1-x)-1&-(k-2)&-1\\
 0&-1&-2&4-(k+1)x&-1\\
 -k&-1&-2&-(k-2)&(2k+1)(1-x)
 \end{pmatrix}.
\]
Division of its determinant by \(-x\) gives the two quartics.
The omitted within-cell directions have eigenvalues at least one.
The cutoffs below are less than one, so the least positive roots
are the actual gaps. At \(n=6\) an untouched cell is empty;
the direct sign test handles that order.

\section{Reduction to cones with near-complete bases}
For a connected graph write
\[
 E=\sum_{ij\in E(G)}(f_i-f_j)^2,\qquad
 V=\min_h\sum_i\deg(i)(f_i-h)^2.
\]
The gap is the minimum of \(E/V\) on nonconstant potentials.
This is the symmetric Rayleigh principle, centering in the degree
weights. When both complementary graphs are connected, Meng and
Zhang's Section 2 gives \(S>2/(n-2)\). In detail take a mean-zero
unit potential: \(E\) is at least the ordinary algebraic
connectivity \(\mu\), and twice \(V\) is at most \(E+n-2\),
by summing squared pair sums over all unordered pairs.
Thus \(\gap\ge2\mu/(\mu+n-2)\).
Chen, Guo and Wang~\cite[Theorem 1.1]{cgw} give
the ordinary sum \(U>69/50\) in this both-connected case
for \(n\ge6\), whence
\[
 S\ge\frac{2U}{n-2+U}>\frac2{n-2}.
\]
For a disconnected member without isolates, the connected
complement has gap at least \(4/n\) by Meng and Zhang, Lemma 3.3.
All remaining pairs have a cone representative.

Set \(m=n-1\) and first take \(n\ge10\).
We bound the proposed third value by a cutoff \(T<2/(m-1)\) with
\begin{equation}
 m^2-2m/T\le\min(8,12m/(m+6)).
 \label{eq:cutoff}
\end{equation}
Both inequalities are strict except that at \(n=10\) equality
may occur in the second, while its candidate gap is strictly
below \(T\). At odd order \(n=2k+1,\ k\ge5\), choose
\[
 T=(k^2+k+1)/[(k^2-1)(k+1)].
\]
At even order \(n=2k+2,\ k\ge6\), put \(b=k+1\) and choose
\[
 T=\frac{(2k+1)kb}{b^2(2k^2-2-(k+2)/(2k))}.
\]
These are trial quotients with values \(b,-a,0\) on the
smaller side, larger side and apex (\(a+b=m\)).
The energy is \(mab\); at odd orders the variance is
\(2a^2b^2(1-1/(k^2+k+1))\), and at even orders it
is the displayed denominator (weighted sum \(-b(k+2)\),
volume \(2k(k+2)\)). The left sides of \eqref{eq:cutoff}
are respectively \(4k(2k+1)/(k^2+k+1)\) and
\(6+7/k+2/k^2\). The first is below 8 and \(12k/(k+3)\) since
\(k>4\); the second decreases from \(65/9\) at \(k=6\),
whereas \(12m/(m+6)\) increases from \(156/19\).
At 10 and 12 choose respectively \(T=10/41,6/31\),
giving \(36/5,22/3\) in \eqref{eq:cutoff}.
The finite sign tests below on the specified candidate graphs
prove their gaps strictly below these cutoffs without any
structural reduction. Since \(8<m\), \eqref{eq:cutoff}
implies \(T<2/(m-1)\).

Therefore any pair at or below the proposed value has a cone
representative whose gap \(t\le T\). Put \(\Delta=m-2/t\);
then \(m\Delta<\min(8,12m/(m+6))\), and \(\Delta<1\).
A minimizing potential can be translated to mean zero and
scaled to norm one on the base: if constant there, translation
to zero gives \(V\le E\), impossible for \(t<1\).
Write \(x\) for this base vector, \(c\) for its apex value,
and \(Q=mc^2+E_{\rm base}(x)\).
Partition by signs, allowing arbitrary placement of zeros,
and let \(d\) be the absolute size difference of the sides.
Set \(u_i=\|x\|_1|x_i|\),
\(P=m\sum_i(1-u_i)^2\), and let \(\mathcal F\) be the
within-side nonedges and cross-side edges.
Meng and Zhang's defect inequality (2), p.~6, takes the form
\begin{equation}
 m\Delta\ge P+4\sum_{ij\in\mathcal F}u_i u_j
                 +m(m-2-\Delta)Q,\qquad P\ge d^2 .
 \label{eq:defect}
\end{equation}
This inequality itself only requires \(t<1\), not the source's
second-extremal cutoff. To see it, \(E=1+Q\) and
\(V\le1+Q+x^\top A_{\rm base}x\) by using shift zero.
The adjacency form is
\(\|x\|_1^2/2-1-2\sum_{\mathcal F}|x_ix_j|\);
\(P=m(m-\|x\|_1^2)\) and \(\|x\|_1^2\le m\).
Insertion in \(E=tV\) gives the first inequality.
Cauchy's inequality on the signed sum of \(1-u_i\) gives the
second; the signed sum of \(u_i\) is zero.

For a cross edge write \(v=u_i+u_j\). Then \(mQ\ge v^2\).
The endpoint terms of \(P\), the edge product and the energy
in \eqref{eq:defect} give at least
\[
 \tfrac m2(2-v)^2+(m-1-\Delta)v^2+
       (\tfrac m2-1)(u_i-u_j)^2\ge m,
\]
since \(m-1-\Delta\ge m/2\) here. This is impossible.
For an internal nonedge, \(P/3+4u_i u_j\ge4m/(m+6)\),
by minimizing its endpoint quadratic at both values
\(m/(m+6)\). Three such charges, allowing shared endpoints,
contradict \eqref{eq:defect}. Hence no cross edge exists,
at most two internal edges are missing, and \(d\le2\).

\section{Exact finite response test}
At 10 and 12 the size imbalance is one. We use the following
test on the eight possible deletion patterns, independently
of the reduction, to certify the thresholds just used.
Let \(0,1,a,d\) denote no deletion, one deletion, two incident
deletions and two disjoint deletions in a clique. A pattern
lists the smaller part first. For the rational cutoff \(T=p/q\),
put \(w=q-p,\ z=sw+q\) on a part of size \(s\).
If its missing-edge graph is \(F\), define
\(Z=zI-wD_F+qA_F\).
The part block of \(q(L-TD)\) is \(Z-qJ\), with \(J\)
the all-ones matrix. For these orders \(Z\) is positive definite
by strict diagonal dominance since \(z>2(w+q)\).
More generally, all feasible patterns below have \(Z\)
positive definite for \(0<T\le1/2\): a single missing edge
has block eigenvalues \(z-w\pm q>0\); two incident deletions
have an antisymmetric direction with eigenvalue \(z-w\)
and symmetric block with positive first diagonal \(z-2w\)
and determinant
\((z-2w)(z-w)-2q^2\ge(w+q)(2w+q)-2q^2>0\),
since \(s\ge3,\ w\ge q/2\). Two disjoint edges use two
single-edge blocks; unaffected positions have diagonal \(z\).

Solving \(Z\) on the affected vertices gives the responses
\(R=q\mathbf1^\top Z^{-1}\mathbf1\):
\[
 \begin{array}{c|l}
 0 & sq/z\\
 1 &(s-2)q/z+2q/(z+p)\\
 a &(s-3)q/z+q(3z-5w-4q)/[(z-2w)(z-w)-2q^2]\\
 d &(s-4)q/z+4q/(z+p).
 \end{array}
\]
For the two responses \(A,B\), the full determinant divided
by \(q\det Z_{\rm small}\det Z_{\rm large}\) equals
\[
 J^*=m(1-T)(1-A)(1-B)-A(1-B)-B(1-A).
\]
This is the rank-one determinant identity and apex Schur
complement, extended through singular part blocks by polynomial
continuation. The form is positive on the codimension-two
subspace of both side sums zero: the side forms are positive and
the apex contributes positive diagonal \(mw\), with no coupling.
At least one negative eigenvalue exists by testing a constant
vector, and there are at most two \emph{nonpositive}
eigenvalues. Congruence with the normalized Laplacian pencil
shows that positive, negative, and zero determinants indicate
gap below, above, and equal to \(T\), respectively.
In the zero case one negative and one zero eigenvalue are forced.

The reduced numerators of \(J^*\) (positive denominators) at
the two transition orders follow.
\begin{center}
\small
\begin{tabular}{rrrrrrrrr}
\toprule
\(n\)&00&10&01&a0&d0&11&0a&0d\\
\midrule
10&2480&-5737&41386&-895163&-2978&-1324033&23648&-7124\\
12&1407&293&11240&-1311333&-37403&-3063158&-503894&-1439\\
\bottomrule
\end{tabular}
\end{center}
Exactly the first two and the proposed third pattern lie
strictly below each cutoff; this proves the cutoff premises
and establishes uniqueness by the reduction.

\section{Strict exclusion at the remaining large orders}
On a side of size \(s\), decompose its potential into a constant
\(X_s\) and a zero-sum vector \(y_s\). Keep apex value \(c\).
Internal energy is at least \((s-3)\|y_s\|^2\): the full clique
contributes \(s\|y_s\|^2\), while the missing graph with at most
two edges has ordinary Laplacian norm at most three.

First take \(n=2k+1,\ k\ge5\), with imbalance two.
Restoring all missing edges gives the proposed graph \(C\) with
gap \(\lambda\le T\). Let \(U\) consist of the side means and
apex, and \(h\) be its degree-weighted mean in the \emph{restored}
graph. Evaluate the defective variance at \(h\). If \(r_i\)
is the deleted degree at a vertex, expansion gives
\begin{equation}
 \begin{split}
 E-\lambda V\ge{}&
 E_C(U)-\lambda V_C(U)\\
 &+\sum_s(s-2-\lambda s)\|y_s\|^2
 +\lambda\sum_i r_i(x_i-h)^2 .
 \end{split}
 \label{eq:restored}
\end{equation}
The first term is nonnegative by Rayleigh, and the error
coefficients are positive for \(s\ge4,\lambda<1/2\).
Equality for a nonconstant potential with a deletion would
force \(y_s=0\) on both sides and equality in the restored
Rayleigh bound. A deleted endpoint would force its whole
side equal to \(h\); the restored gap equation on that
side forces \(c=h\), and the weighted mean condition forces
the other side to equal \(h\) too. This is impossible.
Every deletion strictly raises the unbalanced intact gap.

The remaining odd case has imbalance zero, and the even case
\(n=2k+2,\ k\ge6\) has imbalance one. Apart from the known
first two and the proposed graph, there must be two missing
edges. Normalize the sign-side means to \(+1,-1\) in the odd
case and to \(b=k+1,-k\) in the even case. This is possible
since the base has zero mean, and both sides have nonzero
mass of opposite signs. Let \(r'_s\) be the deletion-degree
vector on a side minus its average. If \(b\) is the larger size,
\[
 \sum_s\|r'_s\|^2\le6-16/b .
\]
Two edges on one side give total squared degrees at most six
and degree sum four; one on each side gives at most
\(4-8/b\le6-16/b\), since \(b\ge4\).
Let \(E_0=\sum_s sX_s^2,\ V_0=\sum_s s^2X_s^2\).
The relation \(\sum_s sX_s=0\) cancels the apex linear term
in energy. Bound the variance at shift zero, use the internal
energy bound above, and discard the nonnegative terms
\(m(1-T)c^2\) and \(T\sum r_i y_i^2\).
Completing squares in the errors using their linear terms
\(2T X_s\langle r'_s,y_s\rangle\) gives
\begin{equation}
 \frac{E-TV}{T}\ge E_0/T-V_0+
 \sum_s X_s^2\sum_{i\in s}r_i
 -\sum_s\frac{X_s^2\|r'_s\|^2}{(s-2)/T-s}.
 \label{eq:squares}
\end{equation}
At odd orders put
\(\delta=k-1/T=(2k+1)/(k^2+k+1)<1/2\).
The first three terms equal
\(4-2k\delta=2(k+2)/(k^2+k+1)>2/k\).
The denominator is greater than
\((k-2)(k-1/2)-k>3k-8\) for \(k\ge5\), so the loss is
below \((6-16/k)/(3k-8)=2/k\).
At even orders \(k\ge6\) the first three terms are at least
\[
 4k^2-(k+1)^2[2+(k+2)/(2k)]
 =3k^2/2-6k-9/2-1/k\ge40/3 .
\]
Since \(T<1/k\), the denominators exceed \(k(k-3)\).
The loss is at most
\[
 \frac{(6k-10)(k+1)}{k(k-3)}
 =6+\frac{14-10/k}{k-3}<32/3 .
\]
In both cases \eqref{eq:squares} is strictly positive,
contradicting \(t\le T\). This excludes equality as well as
better gaps.

\section{Orders six through nine}
The balanced-side response tests from Section 3 give the
following reduced numerators. A dash is an infeasible deletion
pattern; repeated columns at equal sizes represent the same pair.
\begin{center}
\small
\begin{tabular}{rrrrrrrrrr}
\toprule
\(n\)&\(T\)&00&10&01&a0&d0&11&0a&0d\\
\midrule
6&\(1/2\)&1&-9&1&--&--&-29&0&--\\
7&\(13/32\)&273&4355&4355&-31447&--&-92807&-31447&--\\
8&\(1/3\)&1&-8&1&-5&--&-41&1&0\\
9&\(7/25\)&168&3311&3311&-105658&-1057&-24339&-105658&-1057\\
\bottomrule
\end{tabular}
\end{center}
The proposed even-order gaps equal \(T\) at six and are
strictly below at eight. At seven and nine the proposed odd
quadratic evaluated at \(T\) gives respectively \(-13/64\)
and \(-14/125\), proving the candidate below the cutoff.
Both-connected pairs exceed these cutoffs by Section 2
(at seven use \(2(69/50)/(5+69/50)>13/32\)); \(4/n>T\)
in each case. Thus any pair at or below the candidate has
a cone with \(t\le T\).

Let \(D_0=m-2/T\).
The four upper bounds \(mD_0\) on \(m\Delta\) in
\eqref{eq:defect} are \(5,84/13,7,48/7\),
so \(d\le2\).
The cross-edge quadratic has minimum at least
\[
 \frac{2m(m-1-D_0)}{m/2+m-1-D_0},
\]
respectively \(60/11,34/5,140/17,688/71\), strictly above
the four respective bounds. Thus no cross edge occurs.
At nine the candidate lies strictly below \(T\),
so \(m\Delta<48/7=12m/(m+6)\); three internal missing
edges are excluded as before.

At six through eight, any three missing edges of maximum
degree at most two can be charged per edge by
\[
 (m/2)[(1-u_i)^2+(1-u_j)^2]+4u_i u_j.
\]
No vertex is overcharged. The minimum per edge is
\(4m/(m+4)\), so the total is at least
\(12m/(m+4)>mD_0\).
Otherwise every triple of missing edges must share a center.
Any fourth must share it too by considering two of the original
three. Parity and \(d\le2\) give side size at most four, so
the only exception is exactly three deletions sharing a center
in a four-vertex side. At seven the base is then
\(K_3\sqcup K_2\sqcup K_1\), also tested as \(0a\) on two
parts of size three. At eight it is \(K_3\sqcup K_3\sqcup K_1\),
whose gap is at least \(1/3\): setting the apex to zero yields
\(E\ge\sum x_i^2\), \(V\le3\sum x_i^2\) on the base.
This exceeds the candidate.

For imbalance two at seven and nine with at most two
deletions, \eqref{eq:restored} strictly excludes every deletion.
At nine \(s\ge3,\lambda<1/3\); at seven the larger
side has size four and \(\lambda<1/2\), while the side
of size two has missing-Laplacian norm at most two,
improving its error coefficient to \(1-2\lambda>0\).
Every remaining pattern is in the table.
The zero for \(0d\) at eight is above the candidate and the
zero for \(0a\) at six \emph{is} the candidate.
Only the known first two lie strictly below the proposed
third pair. Together with the preceding sections this
proves Theorem 1 for every stated order.

\section{Bounded exact checks and limitations}
The two author enumerators agree on the following census and
integer bins. A bin \(h\) means \(h/840\le S<(h+2)/840\)
for these low entries; repetitions count pairs, not distinct
values, and the fourth bin does not on its own establish ties.
\begin{center}
\small
\begin{tabular}{rrrrrrrr}
\toprule
\(n\)&Unlabelled&Self-complementary&Pair orbits&\multicolumn{4}{c}{First four bins}\\
\midrule
6&156&0&78&358&392&420&497\\
7&1044&0&522&280&316&337&350\\
8&12346&10&6178&248&261&277&280\\
9&274668&36&137352&210&224&234&238\\
\bottomrule
\end{tabular}
\end{center}
In one exhaustive construction append a minimum-degree vertex,
canonicalize within degree and neighbor-degree classes, and
partition by complement codes. On connected graphs
\(W=840D^{-1}A\) is integral (all degrees divide 840 for these
orders) and has real spectrum by diagonal similarity.
Newton identities give the characteristic polynomial from
traces of powers. Descartes' rule applied to its shift by
\(840-p\) exactly counts roots strictly greater than \(840-p\)
because the polynomial is real-rooted. Binary search for the
largest \(p\in[0,840]\) with at most one such root gives
\(\min(840,\lfloor840\gap\rfloor)\); disconnected graphs
contribute zero. Adding the integers separates the first three
pairs from later pairs, and their codes match the candidates.
The other author checker uses graph6 representatives, verifies
completeness via labeled orbit mass, and checks negative pivots
of \((1-x)D-A\) at rational cutoffs with denominators
powers of 17. The leading minors there are nonzero by
reduction modulo 17. The third gaps are isolated in
strict intervals \(p<17^{10}S<p+1\) with numerators
\(1007996950224,809940947364,665288255803,562547048033\)
in order.

The separate automated reviewer independently generated the
small graphs without author input, verified complete labeled
mass, and used a distinct rational spectral test. For connected
\(G\), degree column \(d_G\) and volume \(W_G\),
positive definiteness after grounding one vertex in
\[
 qW_GL-p(W_GD-d_Gd_G^\top)
\]
is equivalent to \(\gap>p/q\), by translating the potential
to vanish at the grounded vertex. Exact leading minors
decide strict positivity, with a zero pivot correctly failing
it. The resulting first three pair codes and narrow root
intervals match the theorem. Two genuine fourth-place ties
at orders six and eight were separately checked by the reviewer;
none affects third place. We make no further-rank classification.
The reviewer also recomputed all 42 feasible finite response
numerators and six impossible entries, and tested the reduced
patterns through order sixteen. Its symbolic checks confirmed
the strict analytic margins and exact root matrices.

The original broad even-order smaller-clique-deletion
prediction failed at 6,8,10. The exploratory floating-point
rankings, stopped slow determinant calculation and failed
preliminary Lean drafts are retained separately from certificates.
The audit's first use of a nonempty-cell quotient at order six,
and a polynomial gcd helper issue, were corrected before the
recorded full check. Eight Lean statements check rational
responses and selected integer inequalities only; the graph
reductions, spectral comparisons and complete proof are not
formalized. Author outputs were reproduced byte for byte in
the historical audit, not rerun in manuscript preparation.
No computer enumeration is used as an extrapolation to all
orders; the analytic proof establishes that claim.

\section{Prior work and disclosure}
Meng and Zhang's Proposition 3.1, Lemmas 3.2--3.3 and
Proposition 3.4 provide the intact polynomial and much of the
cone and connectivity framework. In particular their equation
(2) supplies the defect estimate, and the ordinary connectivity
input is Chen, Guo and Wang's Theorem 1.1.
The present extension raises the cutoff, separates the damaged
unbalanced cases, bounds the two-deletion deviations from side
means and treats the transition orders by explicit signs.
The existing first-two-rank theorem is taken as a literature
input, not reproved or independently certified in full.
A limited historical source screen including connected-complement
results, alternative normalized gap objectives and public
repositories located no equivalent third-rank statement,
but cannot establish priority. All-orders validity here
rests on mathematical implications under the cited inputs.

I designed the AI orchestration, including the instructions and verification steps used throughout the research. AI assistance contributed to mathematical work, automated independent verification and manuscript preparation. Independent human peer review has not occurred.


\begin{thebibliography}{9}
\bibitem{mz} X. Meng and Z. Zhang,
\emph{The first two extremal values of complementary normalized
Laplacian gaps}, arXiv:2612.41195v1 (24 December 2026).
\url{https://arxiv.org/abs/2612.41195v1}.
\bibitem{cgw} Q. Chen, J.-M. Guo and Z. Wang, \emph{Nordhaus-Gaddum type inequalities for Laplacian eigenvalues of connected graphs and its complement}, arXiv:2611.40927v1 (30 November 2026),
Theorem 1.1. \url{https://arxiv.org/abs/2611.40927v1}.
\end{thebibliography}
\end{document}